\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={A counterexample to Huang and Segal-Halevi's monotonicity conjecture for First Fit Decreasing}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\FFD}{\mathrm{FFD}}
\newcommand{\MMS}{\mathrm{MMS}}
\title{A counterexample to Huang and Segal-Halevi's monotonicity conjecture for First Fit Decreasing}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
First Fit Decreasing fills a fixed number of bins one at a time, giving each
bin every remaining item that still fits, from largest to smallest. It can
pack all the items at one bin capacity and leave some out at a larger one.
Huang and Segal-Halevi conjectured a monotonicity property that rules this out,
for the algorithm and for a wider class of packings, once the capacity is at least
$8/7$ of the optimum, the smallest capacity that admits a packing. This was a step
toward dividing chores in polynomial time so that everyone does at most $13/11$
of their fair (maximin) share. We disprove the conjecture with 40 items of positive
integer size and 14 bins: the algorithm packs all of them at exactly $8/7$ of the
optimum and leaves one out at $1439/1256$ of it. So even their weaker property,
which concerns only the algorithm's own packings, fails.
The proof is a short hand calculation, and two independent programs confirm it.

This work has not yet been reviewed by experts.
The proofs, computations, code and text, and the literature searches and reviews, were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip
\noindent\textit{Keywords:} bin packing, First Fit Decreasing, MultiFit,
scheduling, maximin share, chores.

\noindent\textit{MSC 2020:} 68W25, 90B35, 91B32. \textit{arXiv subject:} math.CO. \quad\textit{Cross-list:} cs.GT.

\section{Introduction}

A set $M$ of chores (items, or jobs) with a nonnegative additive cost function $v$ is to be
packed into $n$ bins. Following Huang and Segal-Halevi~\cite{HSH}, we write
$\MMS(M,v,n)$, the \emph{maximin share}, for the smallest possible value of the largest bin cost over all
partitions of $M$ into $n$ bins; this is the optimal makespan on $n$ identical
machines. \emph{First Fit Decreasing} (FFD) at capacity $\tau$ fills the bins one
at a time. For each bin it goes through the remaining chores from largest to
smallest and inserts a chore whenever the total stays at most $\tau$. Chores left
after $n$ bins remain unallocated. Write $\FFD(M,v,\tau,n)$ for the resulting packing.

More room can hurt. Coffman, Garey and Johnson~\cite{CGJ} gave ten jobs that FFD
packs into three bins at capacity $60$ but not at $61$, and Huang and
Lu~\cite[Example~5.1]{HL} gave 17 chores that it packs into four bins at $7.5$ but
not at $7.6$; the smaller capacity is the optimum in both.
This matters for the scheduling algorithm MultiFit, which searches for a good capacity by bisection, and
for the fair division of chores, where agents have different cost functions.
There Huang and Segal-Halevi proved that a version of FFD for several agents
gives every agent at most $13/11$ of their maximin share, but the lack of monotonicity blocked them from attaining exactly $13/11$, rather than
$13/11+\varepsilon$, in polynomial time~\cite{HSH}. They conjectured that monotonicity holds from
$8/7$ of the maximin share on, even for a wider class of packings. We show that this is false:
FFD packs the $40$ chores of Theorem~\ref{thm:main} into $14$ bins at exactly $8/7$ of the maximin
share, but not at a slightly larger capacity.

Disjoint subsets $A_1,\dots,A_n$ of $M$, called \emph{bundles}, are \emph{First Fit Valid} at capacity
$\tau\ge\MMS(M,v,n)$ if, for each $k$, the costs in $A_k$, listed in nonincreasing order
and padded on the right with zeros to length $|M|$, are lexicographically at least
those of every set of cost at most $\tau$ contained in
$M\setminus(A_1\cup\dots\cup A_{k-1})$ \cite[Definition~8]{HSH}. The bundle $A_k$
itself may cost more than $\tau$. The $n$ bins of an FFD packing at any capacity
$\tau'\ge\tau$ are First Fit Valid at $\tau$, since each is lexicographically largest
among the available sets of cost at most $\tau'$ \cite[Proposition~1]{HSH}, and these include all
those of cost at most $\tau$.

\begin{definition}[{\cite[Definitions~14 and~15]{HSH}}]\label{def:mono}
Let $\alpha\ge1$ and $n\ge2$. FFD is \emph{weakly monotone} with respect to
$\alpha$ and $n$ if, for all $M$ and $v$ with $\mu=\MMS(M,v,n)$, whenever
$\FFD(M,v,\alpha\mu,n)$ allocates all chores, so does $\FFD(M,v,\beta\mu,n)$ for
every $\beta\ge\alpha$. It is \emph{monotone} with respect to $\alpha$ and $n$ if,
under the same hypothesis, every First Fit Valid collection of $n$ bundles at
capacity $\alpha\mu$ allocates all chores.
\end{definition}

Monotonicity implies weak monotonicity
\cite[Lemma~8]{HSH}. Since the ratio $\alpha$ in all the counterexamples they could find
was ``very close to 1'', Huang and Segal-Halevi conjectured
\cite[Conjecture~1]{HSH}:
\begin{quote}
FFD is monotone with respect to any $n\ge2$ and any $\alpha\ge\frac87$.
\end{quote}
For positive costs, they proved this for $n=2$ with any $\alpha\ge1$ and for $n=3$ with any
$\alpha\ge10/9$ \cite[Theorem~6]{HSH}. Garg, Huang and
Segal-Halevi~\cite[Lemma~4.2 and Corollary~4.4]{GHS} proved it, at every capacity,
for positive cost functions that are factored (each cost divides every larger one) or bivalued
(at most two distinct costs), and noted that
the general case ``remains unclear''.

\begin{theorem}\label{thm:main}
Let $M$ consist of $40$ chores: one of cost $8792$ and
\begin{center}
\begin{tabular}{lcccccc}
type & $a$ & $b$ & $c$ & $d$ & $e$ & $f$\\
\midrule
cost & $5418$ & $4655$ & $2996$ & $2800$ & $2100$ & $1680$\\
number & $8$ & $1$ & $7$ & $3$ & $4$ & $16$
\end{tabular}
\end{center}
Then $\mu=\MMS(M,v,14)=8792$, and with $14$ bins FFD allocates all chores at
capacity $\frac87\mu=10048$ but leaves a chore of cost $1680$ unallocated at
capacity $(1439/1256)\mu=10073$.
\end{theorem}

\begin{corollary}\label{cor:conj}
FFD is neither weakly monotone nor monotone with respect to $\alpha=\frac87$ and
$n=14$. In particular, Conjecture~1 of~\cite{HSH} is false.
\end{corollary}

All costs are positive. This matters because a counterexample to the conjecture
with a chore of cost zero was already known: a write-up generated by an AI model,
which Niazadeh et al.~\cite{OR} posted and discuss, uses two chores of costs $1$
and $0$ and works for all $n\ge2$ and $\alpha\ge1$. There a First Fit Valid
collection may omit the zero-cost chore because omitting it looks the same as
padding with zeros. Niazadeh et al.\ point out that it does not settle the conjecture
for positive costs or refute weak monotonicity.

Our example grew out of the work on lower bounds for MultiFit. Friesen and
Langston~\cite[Example~2]{FL} used $36$ jobs on $12$ machines, whose optimal
packing a preprint of Fischetti~\cite{Fis} writes as eight bins with jobs of costs $37,12,12$ and four
with jobs of costs $23,23,15$. We kept its pattern of eight large and sixteen small jobs and
changed the jobs in between. The same preprint
also studies the non-monotone behavior of a $39$-job instance of
Friesen~\cite{Fri} on $11$ machines, again with $\alpha=1$, and notes
that it does not refute the conjecture.

\section{The example}

In both runs of FFD, seven of the eight chores of type $a$ are packed with the seven of
type $c$. The idea is that one chore of type $a$ and the one of type $b$ cost
$5418+4655=10073$ together. At capacity $10048$ they do not fit, by $25$, so the eighth
$a$ goes with a $d$ and an $f$, which uses up one of the small chores. At capacity
$10073$ they fit exactly. The types $d$ and $e$ then fill bins of their own. The last five bins, which hold
three $d$, four $e$ and three times five $f$ (last row of Table~\ref{tab:pack}), each end with
$1673$ to spare, $7$ less than the cost of an $f$.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
capacity & bins after the first, in order & unallocated\\
\midrule
$8792$ (an optimal partition) & $ac,\ 7\times aff,\ bef,\ deef,\ 2\times ccd,\ cce$ & none\\
$10048$ (FFD) & $7\times ac,\ adf,\ bde,\ deee,\ 3\times fffff$ & none\\
$10073$ (FFD) & $ab,\ 7\times ac,\ ddd,\ eeee,\ 3\times fffff$ & $f$\\
\bottomrule
\end{tabular}
\caption{Three packings into $14$ bins. In each, the first bin holds only the chore
of cost $8792$. A word such as $aff$ is a bin with one chore of type $a$ and two of
type $f$.}
\label{tab:pack}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The first row of Table~\ref{tab:pack} uses each chore once. The six kinds of
bins after the first cost $8414$, $8778$, $8435$, $8680$, $8792$ and $8092$, in the order
shown, so $\mu\le8792$. Some bin contains the chore of cost $8792$, so $\mu=8792$. Also
$(8/7)\cdot8792=10048$, and $8792=7\cdot1256$ gives
$(1439/1256)\cdot8792=10073$.

At both capacities the first bin takes the chore of cost $8792$ and then has at
most $1281$ left, less than the smallest cost $1680$. We follow the remaining bins.

\emph{Capacity $10048$.} Two chores of type $a$ do not fit together, and neither
does $ab$. So a bin that starts with $a$ takes a $c$ while there is one. It then has
$10048-8414=1634$ left and is closed. This uses seven $a$ and all seven $c$. The last
$a$ takes a $d$, leaving $1830$; no second $d$ and no $e$ fits, and an $f$ does,
leaving $150$. The next bin takes $b$ and $d$, leaving $2593$, then an $e$, leaving
$493$. There remain one $d$, three $e$ and fifteen $f$. The next bin takes $deee$,
leaving $948$. Five $f$ cost $8400$, leaving $1648$, so the fifteen $f$ fill exactly
three bins. This makes $1+7+1+1+1+3=14$ bins, and no chore is left.

\emph{Capacity $10073$.} The first $a$ takes $b$ and fills its bin exactly. Each of
the other seven takes a $c$, which leaves $10073-8414=1659$, too little for an $f$.
There remain three $d$, four $e$ and sixteen $f$. The bins $ddd$ and $eeee$ cost
$8400$ each, as do five $f$, and each leaves $1673<1680$. So $1+1+7+1+1=11$ bins hold
all chores except the sixteen of type $f$, and the last three bins hold fifteen of
those. One is left.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:conj}]
Theorem~\ref{thm:main} contradicts weak monotonicity with $\alpha=8/7$ and
$\beta=1439/1256>8/7$, and monotonicity implies weak monotonicity
\cite[Lemma~8]{HSH}.
\end{proof}

Monotonicity is violated directly by the $14$ bins of the last row of
Table~\ref{tab:pack}. They are an FFD packing at capacity $10073$, so they are First Fit
Valid at $10048$, although $ab$ costs $10073$, and they omit an $f$.

\begin{remark}\label{rem:range}
The same example works for every $\alpha$ with
$8/7\le\alpha<1439/1256$. All costs are integers, so FFD at capacity
$\tau$ makes the same choices as at $\lfloor\tau\rfloor$, and at every integer
capacity from $10048$ to $10072$ it gives the second row of Table~\ref{tab:pack}: the
bins of that row cost at most $9898$, and each chore that is rejected at capacity
$10048$ would bring its bin to at least $10073$.
\end{remark}

\begin{remark}
The conjecture was meant to be used through \cite[Lemma~9]{HSH}. If, for some
$r<13/11$, FFD is monotone with respect to $n$ and all $\alpha\ge r$, then for integer
costs a bisection algorithm gives every agent at most $13/11$ of their maximin share in
polynomial time. For $n=14$, Remark~\ref{rem:range} rules out this hypothesis for
$r<1439/1256\approx1.146$. We do not know whether, for $n=14$ and positive costs, it holds
for some $r$ with $1439/1256\le r<13/11\approx1.182$. With zero costs it fails
for all $n\ge2$ and $r\ge1$, by the example in the introduction.
\end{remark}

\section{Computational verification}

The proof above is complete without a computer. As a check, a certificate file lists
the $40$ chores with labels, the optimal partition and the two FFD packings. Two
separately written programs check it in integer arithmetic. One fills the bins in turn,
as above. The other takes the chores from largest to smallest and puts each in the first
bin where it fits, which gives the same packing. Both confirm that the partition has
largest cost $8792$, that FFD produces the two packings and leaves exactly one chore at $10073$,
and that it gives the same packing at every integer capacity from $10048$ to $10072$.
They also confirm that the $14$ bins at $10073$ are First Fit Valid at $10048$ from
the definition, by comparing each bin with every set of cost at most $10048$ formed
from the chores still available. Both reproduce the failure of monotonicity from $60$ to $61$ in the
example of~\cite{CGJ}. Only the use of
\cite[Lemma~8 and Proposition~1]{HSH}, the reduction to integer capacities in
Remark~\ref{rem:range} and the comparison with the definitions of~\cite{HSH} lie outside the programs.
They run in under a second and are available with the certificate at
\begin{center}
\small\url{https://github.com/6/clank-lab/tree/ffd-monotonicity-v1/results/ffd-monotonicity}
\end{center}

\end{document}